\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Breaking the n\textasciicircum(2/3) barrier for online dynamic planar distances},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\allowdisplaybreaks[1]
\newcommand{\file}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1}\enspace}

\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\Ot}{\widetilde O}
\title{Breaking the $n^{2/3}$ barrier for\\online dynamic planar distances}
\author{}
\date{\vspace{-1.5em}December 2026}

\begin{document}
\maketitle
\begin{abstract}
We maintain exact distances in a fixed sparse embedded planar digraph on $n$ vertices.
Arc lengths are nonnegative polynomially bounded integers. Assignments, including
both increases and decreases, and ordered distance queries arrive online.
Our deterministic structure takes $\Ot(n^{15/23})$ worst-case time per query.
In every prefix with $j$ assignments their total time is
$\Ot(n^{24/23}+j n^{15/23})$, with a separate $\Ot(n^{17/23})$ cap on each assignment.
The amortized update exponent after the initial credit and the query exponent are
$1/69$ below the classical balance of $2/3$.
Preprocessing time and peak space are polynomial. The credit is
charged separately from preprocessing.
We repair a single level of a separator hierarchy. Groups of sources on a face
share distance information through the first meeting of shortest paths.
An increasing private metric and a short list of past edits handle reversals.
We prove the result in Lean for a uniform finite random-access heap with
charged integer arithmetic and collection.
\end{abstract}

\section{Introduction}

Suppose a single arc becomes more expensive. Every shortest path between two
large sets of vertices might use it. Even if both sets lie on the boundary of
one small region, writing out just the changed distances can cost as much as
rebuilding the region. The question is how to leave enough distances implicit
to save work on the next change while still supporting an exact query.

We consider a fixed planar embedding with $m=O(n)$ directed arcs. A request
assigns an arc a new length, or asks for the distance from one vertex to
another, with infinity allowed. Each request may depend on earlier answers.
We suppress powers of $\log n$ in $\Ot$.

\begin{theorem}\label{thm:main}
For every fixed density bound and fixed integer length exponent there is a
deterministic online structure in the heap model of Sections~2 and~9 for the
embedded inputs of Section~2. It uses polynomial preprocessing time and
polynomial peak space with $O(\log n)$-bit addresses. Its worst-case query
time is $\Ot(n^{15/23})$. The assignments in any prefix with $j$ assignments
cost in total
\[
   \Ot(n^{24/23}+j n^{15/23}).
\]
Each assignment takes at most $\Ot(n^{17/23})$ time.
\end{theorem}

\noindent
The additive term is a one-time update credit. For $j\ge n^{9/23}$ it
is absorbed in the second term. This threshold does not absorb preprocessing.
The rate $15/23=2/3-1/69$ applies to the amortized update term and worst-case
queries. The single-update exponent $17/23$ exceeds $2/3$.

\subsection{Comparison}

A dense distance graph (DDG) stores distances inside a piece between its
boundary vertices. With $O(n/r)$ pieces of size $O(r)$ and boundary size
$O(\sqrt r)$, the classical method rebuilds a changed piece in $\Ot(r)$ time.
A query searches a union of DDGs and handles two endpoints locally in
$\Ot(n/\sqrt r+r)$ time. Balancing the terms gives $r=n^{2/3}$ up to logarithms.
The multiple-source method of Klein~\cite{Klein} and its description in
Charalampopoulos, Mozes and Tebeka~\cite[Section~4]{CMT} give this comparison
for nonnegative weight assignments. The fixed division permits worst-case
rebuilding with near-linear preprocessing and space.

\begin{table}[ht]
\centering
\caption{Exponents for exact distances, suppressing logarithms. A star marks
amortization. The last row has the additional credit in Theorem~\ref{thm:main}.}
\label{tab:history}
\small
\begin{tabular}{@{}llcc@{}}
\toprule
Method & Changes & Update & Query\\
\midrule
Fakcharoenphol and Rao (2001)~\cite{FR} & Online, positive & $2/3^{*}$ & $2/3^{*}$\\
Klein (2005)~\cite{Klein,CMT} & Online, nonnegative & $2/3$ & $2/3$\\
Gawrychowski and Karczmarz (2016)~\cite{GK} & Insert, delete & $2/3^{*}$ & $2/3^{*}$\\
Das et al.\ (2022)~\cite{DPW} & Offline assignments & $1/2$ & $1/2$\\
Das et al.\ (2022)~\cite{DPW} & Online decreases & $1/2$ & $1/2$\\
\textbf{This work} & Online assignments & $15/23^*$ & $15/23$\\
\bottomrule
\end{tabular}
\end{table}

Fakcharoenphol and Rao~\cite[Section~3.5]{FR} gave the earlier amortized
construction. Gawrychowski and Karczmarz~\cite[Corollary~4]{GK} improve
logarithmic factors for an update model including changes to the edge set.
The comparison concerns the common fixed-topology problem, in particular
positive polynomially bounded integers. The earlier algorithms use ordinary
graph algorithm cost conventions. We charge arithmetic explicitly in a
finite heap model. The polynomial resource allowance here is much larger
than near-linear space and preparation.

Das, Probst Gutenberg and Wulff-Nilsen~\cite[arXiv version, Theorem~2.1 and Appendices C--D]{DPW}
work with positive real lengths, unit-cost weight operations and a triangulated
plane digraph, with perturbations for uniqueness. Their deterministic
near-square-root bound with near-linear initialization allows online queries
when the weight schedule is known, or online decreases alone. A maximum
over a future interval cannot be computed from past assignments.
Section~8 explains how to use a past maximum instead and accounts for
the rebuilds.

Among the sources checked through 20 December 2026, we found no smaller
balance for exact distances with arbitrary online assignments in the
common integer case. The October result of Karczmarz and
W{\l}odarczyk~\cite{KW} is for Boolean reachability. The distances of
Mozes and Prigan~\cite{MP} are static. Neither Boolean answers nor
approximations suffice here. The historical comparison is separate from
the proof of Theorem~\ref{thm:main}.

\subsection{Idea and proof outline}

Choose pieces slightly larger than at the classical balance. At just this
level, group consecutive sources on a face. For the two extreme sources
in a group, targets with the same difference of distances share a first
meeting of the two shortest paths. Frequently the whole group can route
through that meeting. We also retain a quota of explicit vectors for each
difference. This cap limits the damage from a single increase even when a
large fraction of all distances change.

Section~3 gives the scales and an example. Section~4 constructs the hierarchy
and the searches it supports. Sections~5 and~6 bound the losses and reconstruct
the missing vectors. Section~7 implements the many minima needed in this
repair. Section~8 handles general assignments and pays for occasional large
repairs. Section~9 converts these bounds to costs of a single finite device.

\section{Input, machine and quantitative guarantee}

\head{Input.} Fix natural numbers $D,E$ and take $n\ge2$.

There are $n$ named vertices, $m\le Dn$ directed arcs and $k\le n$ auxiliary ribbons. The fixed
rotation system has two darts per ribbon, reversal interchanging them. The first $m$ ribbons are
genuine arcs directed from end zero to end one. Successor is a permutation with one orbit per
vertex, representing every vertex. The undirected map including the auxiliary ribbons is connected.
The cycles of successor after reversal number $f$ with $n+f=m+k+2$. Neither simple boundaries nor
distinct endpoints of an arc are required.

For disconnected support the embedding is supplied with connecting ribbons. These can be drawn
between components sharing a face, joining components until connected. The theorem takes that
encoding as input. Auxiliary ribbons never supply genuine routes. There is no extra decomposition,
tie breaking, geometry table or online advice in the input. The tape is $n,m,k$ followed for each
ribbon by the two endpoint names, two successor codes and initial price (zero on auxiliary ribbons).

Lengths are in $\{0,\ldots,n^E\}$. An edit assigns any allowed length to a genuine arc, including
its old length. An ordered query can use any two vertices. \file{Exact} requires a witnessing walk
of the reported length and a lower bound against \emph{every} walk, or nonexistence of any walk. The
empty walk is legal. The external answer is $d+1$ for distance $d$ and zero for infinity.

\head{Machine.} We use random access to a bounded heap. The program operates
on null, signed integers and pairs by finite control and a traversal stack.
A step can access a bounded number of addressed records. Scalar arithmetic
is charged quadratically in the combined bit lengths of the operands and
result. Integers occupy chains of digits. Input, output, allocation, stack
steps, root changes and reference-count collection are charged. There is
no primitive to compare two arbitrary trees. Section~9 gives the complete
accounting convention.

\head{Exact budgets.} There exist a device $v$ and constants $b,h,w$ depending only on $D,E$. For
every $n\ge2$ put $L=\lfloor\log_2 n\rfloor+2$, $F=L^h$. There are integral budgets $P,B,J,A,Q$
depending on the size, satisfying
\[
\begin{aligned}
P&\le n^b F, &10(P+Dn+n^E+n+1)&<2^{wL},\\
B^{23}&\le n^{24}F^{23}, &J^{23}&\le n^{17}F^{23},\\
A^{23}&\le n^{15}F^{23}, &Q^{23}&\le n^{15}F^{23}.
\end{aligned}
\]
The same budgets hold for all admissible embeddings and initial lengths at this size. The device has
three finite command trees, for startup, assignment and query, and a capacity exponent. Startup
including storage initialization costs at most $P$. Its peak storage and that of every subsequent
call are at most $P$ words with $wL$ bits available per word. A single startup receipt serves every
legal finite request list. Every assignment costs at most $J$, every query at most $Q$. For $j$
assignments and $q$ queries the two totals are bounded \emph{separately} by $B+jA$ and $qQ$. In
particular $B$ is a one-time credit in the update sum. A bound including initialization is
$P+B+jA+qQ$. The device is deterministic. The guarantees cover every finite prefix, including
adaptively chosen operations, with no probability of error or horizon parameter.

The Lean conclusion includes \file{Service}, an inductive invariant over current weights, the
physical store and a nonnegative credit, and \file{Guarantee}, which quantifies over all
continuations after initialization. \file{Within} requires successful bounded calls across the
prefix. \file{replay} observes the same transition functions and collects outputs and times. Its
history and counters belong to the statement of the theorem. The data structure retains only its
store.

\section{Scales and a worked example}

Let $z=2^{\lfloor \lfloor\log_2 n\rfloor/23\rfloor}$. Then $z^{23}\le n\le 2^{23}z^{23}$. All
estimates below suppress fixed constants and powers of $L$. Width $t$ means at most $\widetilde
O(t^2)$ darts and $\widetilde O(t)$ marked corners on a bounded number of faces.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Upper bound up to logarithms\\
\midrule
Number of top pieces & $z^7$\\
Top-piece width & $z^8$\\
Total top boundary occurrences at the root & $z^{15}$\\
Child width within one top piece & $z^7$\\
Number $R$ of such children & $z^2$\\
Total child boundary occurrences $M$ there & $z^9$\\
Sources per group $s$, groups $g$ per face & $z^6,\ z^2$\\
Quota $H$ per key, heavy keys per group & $z^7,\ z^2$\\
Local restart period & $z^2$\\
\bottomrule
\end{tabular}
\end{center}

Set $s=z^6$ and $H=z^7$. Make groups of $s$ consecutive positions,
with the last group possibly shorter. The number of groups per face is
$\Ot(z^8/s+1)$. Restart a piece on every $z^2$-th local edit.
These choices make $sH$ times the group count and $sM$ both
$\Ot(z^{15})$.

Below a top piece ordinary DDGs are explicit. The next widths descend by factors of $z$ down to 1 in
a fixed number of levels. At each top piece maintain the lower hierarchy twice, once for the true
weights and once for the pointwise maxima seen since that piece's last restart. Repair the latter
top DDG after one nondecreasing assignment (Sections~5--7). Compute the true top DDG implicitly via
the history since restart (Section~8). A root query searches across all of these current DDGs,
opening two endpoints. Only the owner of the edited dart needs a top-piece update. Restart ages
count local assignments.

\head{Example.} Consider three consecutive boundary sources $a,i,b$ with
arcs into $t$ of lengths $1,2,3$. The path from $t$ to $v$ goes via $y$
with lengths $10,1$, and a direct arc from $t$ to $v$ costs $8$.
All three sources reach $v$ through $t$. The two extreme paths meet first
at $t$. Both $t$ and $v$ have endpoint difference $-2$. In fact, once
we know the vector $(1,2,3)$ into $t$, adding $8$ gives the entire vector
into $v$. Here we show ordinary lengths. The implementation compares
consistently perturbed prices, where the common suffix still cancels.

Now edit $(t,y)$ twice within the same epoch. The private price stays at
its maximum so far. The current query from $a$ uses the cheaper of the
private distance and a route using the edited arc at its current price.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Event & Current & Private & Via $y$ from $a$ & Answer to $(a,v)$\\
\midrule
Start & 10 & 10 & 12 & 9\\
Decrease & 2 & 10 & 4 & 4\\
Increase & 6 & 10 & 8 & 8\\
\bottomrule
\end{tabular}
\end{center}
Using the previous discount after the increase would give the wrong answer.
The list records which arcs were edited. Every occurrence reads the latest
price, and a current suffix search accounts for any further edits. In
contrast, a rise above the private maximum can require a repair.

\section{From the input rotation to an exact searchable hierarchy}

\subsection{Completion and arithmetic}

We use combinatorial maps throughout. A dart is directed from its vertex
to the vertex of its reverse. The next dart around a face is the successor
of its reverse at that vertex. A corner remembers a position in this walk,
so several corners may name the same vertex. We call the two opposite darts
together a ribbon.

Subdivide every ribbon into three. Insert a ring indexed by corners and a central cone inside every
subdivided face. The rotation is constructed by following and inverting the input permutations. Each
subdivided dart gives three triangular faces. For $r=m+k$ this gives $9r+2$ vertices, $N=54r$ darts
and $18r$ faces. Indeed the subdivision adds $2r$ vertices, the rings
add one per subdivided dart and the cones add $r+2-n$. Between an old side
and the corresponding ring edge triangulate the quadrilateral with a fixed
diagonal. The third triangle on this ring edge is on the cone side.
Even a loop or a two-sided face now has distinct consecutive subdivision
vertices and a ring of length at least three. Ring vertices are fresh for
individual positions. Thus these triangles give a simple spherical
triangulation even for repeated corners.

For a genuine arc of length $a$, give its three forward darts primary lengths $0,a,0$. Charge every remaining dart
\[
T=(N+n+1)n^E+1.
\]
A shortest finite input distance is at most $n\,n^E$ by cycle deletion. Every input walk lifts at
the same primary cost. A walk between original vertices costing less than $T$ consists entirely of
complete forward triples, so projects at the same cost. In the completed graph all pairs have finite
distance. Recover the input answer by returning infinity for primary cost at least $T$. Reassignment
changes only the middle dart.

For canonical paths direct one unit from every face to a fixed root in a dual tree. Let $D_e$ be the
signed sum on the dual dart corresponding to $e$, with opposite signs on reversals. Put $p=2N+1$.
The initial code of a primary price $a_e$ is
\[
(2N+1)p\,a_e+p+D_e.
\]
The low part is strictly between 0 and $2p$. A simple optimum uses at most $N$ darts, so division by
the leading scale recovers the primary optimum. Positive encoded lengths handle zero primary cycles.

\begin{lemma}[Uniqueness]
All darts tight for any one vertex potential in the encoded metric lie on an undirected forest. In
particular shortest paths are unique.
\end{lemma}
\begin{proof}
For any vertex potential, edges agreeing with its gradient modulo $p$ in the drain coordinate lie in
a forest. Indeed, a cycle would enclose a nonempty set of faces on the side away from the root. The
gradient pairs to zero around the cycle, while twice the signed drain sum has magnitude twice the
number of faces there, strictly between 0 and $p$. The discrete proof shows that every proper
nonempty face set has a noncompliant edge on its boundary, by applying the doubled pairing to the
set or its complement away from the root. The noncompliant edges therefore span the dual. Their dual
spanning tree has a complementary primal tree containing every compliant edge. The rule survives
restriction to submaps and reversal. Applied to tight distances it gives unique directed shortest
paths.
\end{proof}

\subsection{Finding and representing balanced divisions}

Use a piece with marked corners on designated hole faces and triangular ordinary faces. Add
temporary fan spokes in the holes for splitting. The three phases balance piece darts, inherited
marked corners and inherited holes in cyclic order. A vote is assigned to a triangle for each object
of the current phase. No triangle has more than three votes. A cut is a bond in the dual, meaning
that both sides are connected and nonempty. For $a$ piece darts let $u=2^{\lfloor(\lfloor\log_2
a\rfloor+2)/2\rfloor}$. The cut needs at most $40u+2$ boundary incidences in the piece. Each side
has at most $11/12$ of the original votes plus one.

\begin{lemma}[Short division]
When a piece needs splitting, a cut with the preceding bounds can be found in polynomial time by a fixed procedure.
\end{lemma}
\begin{proof}
Use a primal breadth-first tree and its complementary dual tree. With each triangle of weight at
most a quarter of the total, the dual tree of degree at most three has a subtree edge balancing both
sides at a quarter or better. Follow a side heavier than three quarters if necessary. At a vertex
with no such side, some incident side has weight at least one quarter by the bound on the vertex
weight. If the current phase has fewer than 12 votes, use the dart phase to choose a cut. The
additive slack already gives the desired balance for the current phase. A fundamental primal cycle
for the edge follows two tree arms and the edge. To shorten it, consider components of triangles
whose vertices all have breadth level at least $i$. Their complements are connected, and their
boundary edges lie at level $i$ since adjacent levels differ by at most one and faces are triangles.
The sum of horizontal counts over levels is at most the fan's dart count. For $t$ with $t^2$ at
least that count take two levels with at most $t$ horizontal darts each, at most $2t$ apart,
bracketing the disappearance of a component heavier than $11/12$. Level zero works at the lower
extreme.

If an upper component carries more than $1/12$ it gives the cut. Otherwise discard the light low
exterior and, as needed, the light upper component containing the high part of the cycle. Inside the
remaining band keep the subtree labels. On the two arms at most two edges run between each pair of
consecutive levels. Together with the rims and the exceptional edge this gives the bound $10t+2$ in
the triangulation. A bond with the same labels in the band is obtained by taking the component of a
designated positive face and filling all complementary components except the one containing a
designated negative face. The key detail is that a subcut changing on the band cannot be supported
on the rims alone. A minimal separating subcut there would be connected and contained in just one
rim, whose exterior or interior already connects the band. A subcut using an arm has to use both
transitions at that level by cancellation across the level cut. It must continue up to the top of
the arm in the band, since an earlier last transition would occur alone at a vertex. The possible
horizontal closing edge is common to any closing subcut there. Thus two disjoint subcuts cannot both
change in the band. Disagreement after filling would produce just such a pair by taking the filled
cut and its difference from the trimmed labels. Discarding two light zones leaves at least
$1/4-2/12=1/12$ of each side.

For the size conversion, every fan triangle uses a boundary occurrence
of a hole. The number of darts after adding the fans is at most $3a$.
Thus we may take $t=4u$, since $u^2\ge a$. Enumerate one case bit, two bounded levels and four
faces, evaluate the components and check the cut.
\end{proof}

In a split keep the edges incident to each side, with both directions.
A seam edge is kept on both sides. Its two darts and adjacent corner
records account for the duplication. Each dual side is connected,
so the opposite region forms one new hole after restriction, in addition
to surviving inherited holes. The program computes retained rotations by skipping deleted darts,
reconstructs the face walks, marks the seam and records the unique owner of each dart. Duplicated
vertices are marked at the interfaces. A child copy of a dart outside its owner pays $T$. Its walk
therefore projects at no smaller cost than a parent walk. Conversely split a parent walk into
maximal runs of equal owner. Each run lifts exactly and changes child at a marked vertex. This
proves equality of the parent metric and the union of the child DDGs on visible vertices. It also
proves locality of a reassignment.

For the quantitative argument take $d=128(\lfloor\log_2 N\rfloor+9)$ and $c=(100000(d+1))^2$. Stop
at width $t$ when both dart count $a\le ct^2$ and mark count $m_0\le ct$ hold. Each split adds at
most one hole, and a hole phase gives at most $(11f_0+24)/12$ holes from $f_0$ holes. Phase caps 48,
49, 50 suffice. The size phase contracts large pieces even after adding the boundary. For the depth
estimate, in a nonterminal piece $a>ct$ because $m_0\le a$. Each child
retains a subset of the darts. On the size phase a child has at most
$11a/12+1+40u+2$ darts. Since $a>c$ and $u^2\le4a$, this is at most
$15a/16$. Three consecutive splits therefore shrink size by this factor.
The slack in $d$ covers the first and last incomplete rounds and the
change in initial size across divisions. Write $\mu=a+t m_0$. A split occurs only if $\mu\ge ct^2$.
Added mass is at most $4t(40u+2)$, at most $\mu/(2d)$ by the choice of $c$ and $u^2\le4a$. Thus
frontier mass is at most $2\mu$. Charging each internal node at least $ct^2$ at its level yields,
for $R$ children at the frontier and $M$ marked vertex occurrences there,
\[
 tM\le 2\mu,\qquad ct^2 R\le ct^2+2d\mu.
\]
At the root $\mu=N$. In a parent fitting width $zt$ we have $\mu\le 2c(zt)^2$. These give the scale
table by substitution. For example, the root with
$t=z^8$ gives $R=\Ot(z^7)$ and $M=\Ot(z^{15})$. In a top piece with
$t=z^7$ the corresponding bounds are $\Ot(z^2)$ and $\Ot(z^9)$.
Polynomial preparation covers enumeration of cuts, breadth-first trees,
face records, owner indices and the directories routing marks and arbitrary
vertices. Each finite enumeration uses only a fixed number of indices
of polynomial range. Components can be determined by repeated scans until
no additional vertex is reached.

\subsection{Rectangles, scalar lookups and shortest-path search}

A DDG is the matrix of local distances between marked vertices. For each vertex in a row or column
list use a designated boundary occurrence. On one face, paths with interleaving endpoints meet.
Exchanging suffixes proves the Monge inequality on separated lists with one order reversed. Split
offsets into halves, output both off-diagonal rectangles and recurse on the two diagonal blocks,
ending at single positions. Row plus column counts sum to a logarithmic factor times the number of
positions.

\begin{lemma}[Two boundary faces]
For two face lists of total length $b$, the distance
matrix admits a partition into Monge rectangles of total row plus column
count $\Ot(b)$. Each position in either list appears in only
$\Ot(1)$ rectangles. The partition can be built within the same total
bound given probes for distances and path windings.
\end{lemma}
\begin{proof}
Two different faces need a further partition. Use a unit current on a dual path between them. To fix
origins in the two face walks correct twice the signed path integral by subtracting twice the source
suffix pairing and adding twice the target suffix pairing. Here a suffix consists of the darts from
the chosen corner to the end of the corresponding linear face list. The corrected integer is the
winding. Along either coordinate it is monotone with at most one jump of two, so it has at most
three values on the whole grid.

For detail, take the two paths from ordered source corners to one target, cancel their common suffix
and assign a bit to each source gap between the corners. Extend the bits across the dual complement
of the shortest-path tree toward the target. The jump across primal edges is the signed difference
of the two paths. This follows by telescoping at the vertices and uniqueness of a flow supported on
a tree. Subtracting the source interval leaves a value constant on each face. Pair with the fixed
dual path to obtain twice its bit on the opposite face as the winding difference. Reversal gives the
column statement. For $i<j$, $k<l$ in facial order, equal windings at $(i,k),(j,l)$ make both
differences through $(j,k)$ zero. Subtract the corresponding forward and reverse sectors. Across
edges the middle path cancels. The positive part has jumps at $i,j$ on the source face and no others
around faces. Its edge differences are supported by the two remaining paths. If the paths were
disjoint, pairing those differences with the gradient of the first path's vertex indicator would
give zero, yet the two jumps telescope to two. Thus the paths meet, giving Monge on each constant
rectangle after reversing the target order.

On a target interval output the rows constant there, grouped by winding. Pass mixed rows to both
halves. A row stays mixed in at most one half. The total dimensions and construction work per level
are linear up to logarithms, including empty rectangles. At a given depth a row can be output at
most twice and a
target appears in at most three output rectangles. Endpoint probes suffice
to decide constancy, by monotonicity. The depth is logarithmic. Use a single row or column for each
extra endpoint outside the lists.
\end{proof}

To compute these windings the algorithm carries one packed price. At each piece include $50^2$
signed fields, using zeros in unused slots. With current pad $p$ and $a$ darts set $r_0=p(2a+1)+1$.
Grow a coded edge value $b$ to $r_0 b+p\,\sigma_e$ for a sign field $\sigma$, and the pad to $p
r_0$. The change is congruent to the old signal modulo $p$. On simple paths the added magnitude is
at most $pa$, so path choices persist. Adding $pa$ to a new distance before division by $r_0$
recovers the former distance. Successive divisions and differences therefore recover the path sums
as well as the parent's packed distance. Fixed depth and fixed field count keep all magnitudes
polynomial, with very large constants.

\head{Search.} For rows $i<i'$ and columns $j<j'$ we use the convention
$D_{ij}+D_{i'j'}\le D_{ij'}+D_{i'j}$. Adding constants to rows
preserves this inequality. Choose earliest minimizers. If a row in a
later block beats all rows of an earlier block at one column, it continues
to do so at every later column, by applying the inequality to each earlier
competitor. Thus the minimum of two contiguous blocks has just one switch
between the blocks. The same property holds after transposition.

The search settles a minimum available seed or offer from a settled row to an unsettled column. The
usual first unsettled vertex on an optimal path proves each extraction exact. Maintain a binary tree
of shifted row minima with one switch per merge, located by binary search using Monge order. A
transposed tree gives minima over live columns. Inserting a row changes the winning row on an
interval. Patch that interval in a cache of minima using whole subtrees of the column tree. Erasing
a column changes one position. Each edit uses polylogarithmic work including scalar probes. A tree
over all rectangle and seed minima supplies the next extraction. Notify every occurrence of the
extracted vertex by a directory built from the actual lists. Each position is notified at most once.
A rectangle tree has logarithmic height. Each
binary search probes two child envelopes by descending their trees.
A newly winning row beats earlier rows on a suffix and later rows on a
prefix, giving precisely the interval to patch. On a covered subtree
the minimum for this one row over live columns is one transposed probe
plus its shift. Partial changes descend the two boundary paths and retain
unchanged subtrees. This proves the polylogarithmic bounds, including
removal of a live column. Summing notifications gives time linear up to
logarithms in the total rectangle dimensions, seeds and number of
extractions.

Expose an unmarked endpoint by dispatching it to one incident child. Every other needed copy is
marked. Repeat inside that child, computing extra rows and columns by forward and reverse solves.
This also handles a fixed number of hidden vertices in local searches. At width $z^k$, $k\ge1$, a
search costs $\widetilde O(z^{k+1})$ from the child dimensions and the constant number of smaller
exposures. At width 1 the piece is polylogarithmic. Rebuilding a width-$z^k$ explicit table and
descendants costs $\widetilde O(z^{2k+1})$ by computing the rows and summing the child costs. At the
single repair level an ordinary edit changes one width-$z^7$ subtree per metric, costing $\widetilde
O(z^{15})$. A whole top-piece start costs $\widetilde O(z^{17})$ including the repair state below.
The root query uses $\widetilde O(z^{15}+z^9)$ work.

\section{Which explicit labels can change?}

Fix a top piece and one of its marked faces. Let $\delta$ denote the current private packed
distances within that piece. Use the ordered marked positions of the face as sources. Partition them
into $g$ consecutive disjoint groups of length at most $s$. The targets are $M$ occurrences, one per
marked vertex in each child. The same vertex may have several occurrences. For a group with endpoint
vertices $a,b$, give an occurrence at $v$ the key
\[
\kappa(v)=\delta(a,v)-\delta(b,v).
\]
The stored key has a common nonnegative shift. For each key select exactly
$\min(H,\mathrm{multiplicity})$ occurrences. Maintain their full vectors of distances from the
group, and maintain one-edge minima from those rows inside each child. The unselected records have
the representation in Section~6.

Three facts about the encoded metric suffice for the repair.

\head{Circular comparisons.} For fixed $v,t$ and an arbitrary threshold, the sources $i$ satisfying
$\delta(i,v)-\delta(i,t)\le c$ and their complement cannot alternate four times on a face. A
preferred vertex retains its preference along a shortest path to its preferred site, by triangle
inequalities. Both vertex sets are therefore connected whenever nonempty. On a sphere their cut is a
bond, hence has at most two transitions on one facial walk by the tree and cotree argument. Three
transitions already follow from four alternating positions in linear order. This works for either
tie convention and in the reverse graph. For a fixed target, the sources whose shortest paths use a
specified dart form a subtree of its reverse shortest-path tree, so the same conclusion applies to
users versus nonusers.

\head{Equal keys give the same first meeting.} The shortest paths from $a,b$ to $v$ meet and
coincide from their first common vertex $x$. For all targets with key $k$ both paths are tight in
the potential $\min(\delta(a,\cdot),\delta(b,\cdot)+k)$. Indeed a strict improvement at any
intermediate vertex would improve the corresponding shifted bound at the tied endpoint. All these
tight edges lie in one forest. Its unique undirected path from $a$ to $b$ gives the same arms and
the same meeting for every such target. The coincident-source case gives that source.

\head{At most one defective group for a target.} Call a group defective at $v$ if some source in it
fails to go through the endpoint meeting on the way to $v$. In the reverse shortest-path tree toward
$v$, the signed difference of the two endpoint paths consists of their two arms. Mark precisely the
intervening half-open interval of gaps on the source face. Propagate the bits away from this face
through the complementary dual tree. The difference across a dart and its reverse is the arm current
by the same telescoping argument as for winding. Fix one incident probe at $v$. With bit zero there,
an interior source cannot reach the probe while avoiding the arms. The bit is constant through any
avoiding vertex rotation and across each avoiding edge, whereas the interior corner has bit one. A
path hitting either arm follows it through the meeting by uniqueness. Endpoints already have this
property. Thus a defect requires a one at the probe. For a fixed $v$ this probe inherits a single
source gap independently of the group. Disjoint groups cannot both contain it.

\subsection{The alarm}

Suppose dart $e=(t,u)$ has old encoded weight $\lambda$ and its private weight can only rise. For
each target $v$ let $F(i)=\delta(i,v)-\delta(i,t)$. Its upper bound is $\lambda+\delta(u,v)$,
attained exactly when the old shortest path uses $e$. Let $p_v$ be the maximum of $F$ over the
endpoints of \emph{all} groups. Warn a group at $v$ if any of these conditions holds.

\begin{itemize}
\item Either endpoint attains $\lambda+\delta(u,v)$.
\item Its two endpoint values are different and their maximum is $p_v$.
\item The group is defective at $t$.
\end{itemize}

\begin{lemma}[Loss bound]
Remove every warned selected occurrence. Every remaining
vector and its key are unchanged, and the number $\ell$ removed on one face
is at most $5M+gH$.
\end{lemma}
\begin{proof}
Every old user is caught. If only an interior source attains the upper bound, its value exceeds both
endpoint values. A larger sample outside the group than the maximum of those two would violate
circular comparisons at that maximum. Thus unequal endpoints trigger the second test. If the
endpoints agree, $t,v$ have equal key. Let $x$ be their common endpoint meeting. In a group without
a defect at $t$, every source $i$ satisfies
\[
F(i)\le \delta(i,x)+\delta(x,v)-\delta(i,x)-\delta(x,t)
     =F(a).
\]
This precludes a strictly higher interior value.

For each occurrence at most two groups mix users with nonusers. At most two groups satisfy the
second test, by splitting the samples at $p_v$ using the strict threshold. At most one group is
defective at $t$. In every remaining warned group both endpoints use $e$, so $\kappa(v)=\kappa(t)$
by cancellation. The quota pays for at most $H$ selected occurrences of that key per group. With
$\ell$ the number of selected occurrences removed over this face, including all false positives,
\[
\ell\le 5M+gH.
\]
Every surviving selected vector and its key are unchanged. Its old shortest paths still have the old
length, and no path became cheaper.
\end{proof}

\subsection{Computing the tests}

Endpoint keys, gap samples and usage tests use forward searches from the endpoints, reverse labels
into the tail and forward labels out of the head. For each group the implementation can scan all $g$
endpoint pairs for each target. Even $g^2M$ fits the budget. For a defect at the tail we need the
first meeting and the distances into it. With $x$ that meeting, compare $\delta(i,t)+\delta(a,x)$
with $\delta(i,x)+\delta(a,t)$ for every group member.

To compute a meeting for sources $a,b$ and target $v$, expose those vertices. Two forward searches
and one reverse search give the common tight visible vertices. Pick $y$ among them maximizing
$\delta(y,v)$. If $y$ is a source it is the desired meeting. Otherwise find one strict tight
incoming DDG arc on each arm at $y$ by scanning the eligible columns. If the desired meeting is
hidden, it must lie on both incoming segments. A visible predecessor strictly before $y$ on one arm
cannot be on their common suffix by maximality of $\delta(y,v)$. Different entering children can
share only marked vertices, so different children force the meeting to be $y$. For a common child
recurse with the two arc origins and $y$ inside that child. Tight projected subpaths and uniqueness
preserve the first meeting under this recursion and under the extra price fields. Leaves have
explicit darts. Just one chain is descended. The cost per meeting is $\widetilde O(z^9)$.

\section{Filling slots and recovering missing vectors}

Switch to the new private prices, denoting their metric again by $\delta$. Recompute keys from the
endpoints. Fill the quota for each new key, first retaining every survivor. This is possible since
the survivor keys persist. Let $f$ be the total number of newly filled slots. A key with more than
$H$ occurrences is heavy. There are at most $M/H$ such keys per group. For each heavy key compute
one representative meeting $x$. The equal-key lemma applies even to different target vertices.

Let $C$ bound all local encoded distances. Compute labels to and from $x$ and run one
simultaneous-source search with initial values $C-\delta(i,x)$ at the group sources. The resulting
label at $v$ is
\[
\min_i\{C-\delta(i,x)+\delta(i,v)\}.
\]
Every term is at most $C+\delta(x,v)$. Equality of the minimum with this bound holds exactly when
all paths go through $x$. Call a heavy occurrence \emph{covered} if this equality holds for its
meeting. One can read its vector entry by adding two distances. The tests take $\widetilde
O(z^{11})$ per group since there are $\widetilde O(z^2)$ meetings, each with a bounded number of
searches.

Store an explicit vector if the occurrence is selected \emph{or uncovered}. This includes heavy
occurrences that failed the test and missed the quota. Only selected vectors participate in the
permanent row minima. Let $p_0$ count uncovered nonsurvivors across the face. Every such occurrence
of a light key is newly selected. Failure of the meeting property occurs for at most one group per
occurrence by Section~5. Hence $p_0\le f+M$. An extra explicit copy of a covered entrant can be
generated directly from its meeting.

\subsection{Restricted shortest paths}

For each group, classify the occurrences using the surviving selection and the new coverage test.
Coverage is constant on copies of a vertex. If an uncovered vertex has a surviving copy, temporarily
make \emph{all} its copies available as incoming rows at that exact price. Charge the additional
copies to $p_0$. Use the term \emph{warm} for these and the surviving rows. For vertices without a
survivor or coverage keep all their occurrences in a restricted search. Call those vertices
\emph{cold}. Sorting or indexing by vertex prevents an arbitrary representative from losing an
incoming edge in another child.

Fix a source $i$. For each cold vertex $v$ seed the search with the minimum of the following, capped by $C$.

\begin{itemize}
\item Zero if $i=v$.
\item $\delta(i,y)+\delta_j(y,v)$ over cold target occurrences in child $j$ and warm rows $y$ in
that same child. Here $\delta_j$ has been decoded to the parent's metric units.
\item $\delta(i,x)+\delta(x,v)$ over all the group's heavy meetings $x$.
\end{itemize}

\begin{lemma}[Recovery]
The restricted search using just the cold vertices, the induced child rectangles and these seeds
recovers every missing entry exactly.
\end{lemma}
\begin{proof}
No seed underestimates the distance by the DDG projection and triangle inequalities. Take a shortest
path in the full child union to a cold vertex. If it stays cold, it starts with the zero seed.
Otherwise use its last edge from outside to inside. A warm origin supplies the direct offer in that
child. At a covered origin $y$ use its heavy meeting $x$. The equality
$\delta(i,y)=\delta(i,x)+\delta(x,y)$ and the bound $\delta(x,v)\le\delta(x,y)+\delta_j(y,v)$ give
an offer no larger than the optimal prefix through that edge. The rest of the path is cold. This
proves exact reconstruction by the restricted solve. Seeds and the restricted rectangles count every
cold incidence, including repeated vertices.
\end{proof}

For direct offers maintain the binary row-minimum trees of Section~4 with shifts given by each
selected source vector. Remove lost rows, patch temporary rows for the restricted solve and install
newly selected rows in the permanent version. Each edited row has polylogarithmically many directory
occurrences by the rectangle partition. For every source rebuild the owner child's trees, since its
entry prices may change globally. All other children have unchanged prices and need only the row
edits. The owner width is $\widetilde O(z^7)$, so full owner rebuilding for $\widetilde O(z^8)$
sources fits $\widetilde O(z^{15})$.

Restricting a rectangle to sorted sublists preserves Monge order.
To avoid scanning a full matrix for a sparse restriction, index occurrences
by child and rectangle. Build the sublists by visiting the cold occurrences
and their directory entries, routing copies of a vertex to the same
search label. Likewise, probes of the direct offers access only the
trees for the rectangle occurrences of the target. Thus beyond the
owner rebuild and the child list, work per source is linear up to logarithms
in the affected incidences, once the meeting minima are available.

\section{Counting comparisons without a curve assumption}

The meeting offers require many minima with the same profiles and different shifts. For a source
interval of length $a_0$ and a roster of $b_0$ sites let $d(i,x)$ be the distance to site $x$.
Precompute one global minimizer of each ordered difference $d(i,y)-d(i,x)$ by scans, in $\widetilde
O(1+(a_0+1)(b_0+1)^2)$ time. For a given target the additive shifts $c(x)$ are fixed. Construct a
binary interval tree for the minimum of $d(i,x)+c(x)$.

\begin{lemma}[Shifted minima]
After the stated preparation, each choice of
shifts takes $\Ot((1+b_0)^3)$ time to index and $\Ot(1)$ per lookup.
\end{lemma}
\begin{proof}
On a nonempty interval choose a winner $x$ at the left endpoint. Against each $y$ check both
endpoints and the precomputed minimizer for $y$ minus $x$ if it lies inside. These tests suffice.
Any strict interior loss with both endpoints weakly won by $x$ would give a value of the difference
strictly below both endpoints. A global minimizer outside would yield four alternating positions at
this interior threshold. Thus a loss is detected even when several minimizers tie. If every test
passes store the winning identifier. Otherwise split the interval in halves.

Each split has some ordered pair with a weak win followed by a strict loss. Two disjoint intervals
cannot witness this for the same pair by circular comparison at the shifted threshold. More
precisely the number of witnessing pairs in the two children sums to at most the parent's count.
With $k$ levels left and $t_0$ witnessing pairs, the construction charges at most $(1+2kt_0)(b_0+1)$
candidate units. At a split $t_0\ge1$, which pays for both child roots. This gives $\widetilde
O((1+b_0)^3)$ work per target and polylogarithmic lookup. An empty roster returns the cap. Repeated
sites and ties are allowed.
\end{proof}

For a group, $a_0\le z^6$ and $b_0=\widetilde O(z^2)$, so preparation is $\widetilde O(z^{10})$ and
a target costs $\widetilde O(z^6)$, chargeable to its missing vector. In particular the count uses
only a
four-position exclusion. No geometric arrangement bound is required.

\section{General replacements and the amortized bound}

\subsection{Current distances from a private increasing base}

Within a local epoch let $w$ denote the true packed prices, $u$ the private packed prices and
$\mathcal L$ the list of edited darts. Initially $u=w$ and the list is empty. Assign a new primary
value to the true dart and its maximum with the old private value to the private dart. The packing
has a fixed positive leading scale and a fixed low part for this piece, so $w\le u$ remains true.
Outside $\mathcal L$ there is equality. On a nonrestart edit prepend the dart to the list, including
repetitions. Use the current prices in every formula. For example a reversal $10\to2\to6$ leaves the
private value 10 and current value 6 within an epoch.

\begin{lemma}[Current distance]
For a source $i$ and target $v$ the exact formula is
\[
d_w(i,v)=\min\left(d_u(i,v),\
 \min_{e=(t,y)\in\mathcal L}
     \{d_u(i,t)+w(e)+d_w(y,v)\}\right).
\]
\end{lemma}
\begin{proof}
The outer minimum includes the first term when the list is empty. Every candidate dominates a true
walk cost. On a shortest true path either all darts avoid the list or its first listed dart has a
prefix with unchanged prices. The corresponding term is then no larger than the optimum. This
argument also works with a cap known to dominate the optimum. It handles arbitrarily many later
discounted darts without replaying obsolete values.
\end{proof}

Use reverse private searches into listed tails and forward true searches from their heads, all in
the maintained lower hierarchies. No search uses the top DDG being constructed. The list length is
less than $z^2$ between restarts. For each source face use Section~7 with profiles $d_u(i,t)$,
shifts $w(e)+d_w(y,v)$ and the whole facial list. This costs $\widetilde O(z^{11})$ for searches,
$\widetilde O(z^{12})$ for the pair minima and $\widetilde O(z^{14})$ for the charts of all marked
targets. A lookup compares a chart entry with the private entry. Extra endpoints are exposed in the
current
lower hierarchy. All distances seen at the root therefore refer to the
same current prices. When a rectangle needs winding information the
lookup returns the packed optimum, so the path fields are also current.

\head{Cost of the reduction.} In a generic reduction from increase-only DDGs, a build of cost $P_r$
every $\Delta$ edits contributes $P_r/\Delta$ per edit on average. A rebuild of an overlay by
$\Delta$ searches of dimension $\widetilde O(\sqrt r)$ with entry cost $Q_r$ would contribute
$\widetilde O(\Delta\sqrt r\,Q_r)$, subject to the required search and access interfaces. Balancing
gives a term of order $\sqrt{P_r Q_r\sqrt r}$ in addition to the increasing-base update cost, with
rounding and scale restrictions. The displayed averaging alone gives no worst-case schedule and a
scalar lookup alone supplies no path or winding information. Theorem~D.1 of the arXiv version of Das et al.~\cite{DPW}
states an \emph{amortized} update bound for the DDGs. The proof fixes one piece. If the starting
charge $P_r$ is per piece, installing $O(n/r)$ copies can cost $O((n/r)P_r)$ before any edits. When
$P_r<\sqrt r\,Q_r$, rounding the period up to one leaves a $\sqrt r\,Q_r$ term. A worst-case
conversion, as contemplated in their Section~2, would also need a schedule for overlapping builds
and replay with a worst-case increase procedure. Here the maxima
refer only to past edits. Each restart rebuilds just one piece from the
current prices and the fixed topology. Global preprocessing is never
repeated.

\subsection{Ledger}

For a face write $a_1$ for the old selected count. The new count is $a_1-\ell+f$. Set
$\phi=2(gM-a_1)$. The variable incidence work is $I=\ell+f+p_0$. Since $p_0\le f+M$,
\[
I+\phi'-\phi\le 3\ell+M\le 3(5M+gH)+M,\qquad I\le 3gM.
\]
This pays for a possible surge of entrants even when few slots were lost in the current edit. For
the owner width $d_0$ the regular work parameter on a face is exactly
\[
U_0=g+z^{11}g+(s+1)(2R+d_0+1)g.
\]
The group computation over that face uses $U_0+(s+1)I$. Here $z^{11}$ per group pays for full
incidence scans, alarms, key dictionaries, certificates and pair minima. The repeated term pays for
both child-list traversals, the owner rebuild and the variable row changes, charts and restricted
solves. Include a further $z^{11}$ per face for inspections and the face-list length once. These are
parameters in uniform program bounds with polylogarithmic overhead. The separate recomputation of
the common layout costs $\widetilde O(z^9)$.

Multiplying $\phi$ by $s+1$ and summing over at most 50 faces gives a potential $\Phi$ per piece.
Replacing $I$ by $3(5M+gH)+M$ gives a payment of $\widetilde O(z^{15})$ since $sM,sgH,sd_0g$ are
each $\widetilde O(z^{15})$. The work on an individual edit is $\widetilde O(z^{17})$ since
$sgM=\widetilde O(z^{17})$.

Let $\Phi_{\max}$ be the potential with every selection empty. It depends only on the topology and
scale and is $\widetilde O(z^{17})$. Put
\[
\rho=z^{15}+\lfloor\Phi_{\max}/z^2\rfloor+1,\qquad
\Psi=\Phi+\rho|\mathcal L|.
\]
Normally take the work parameter $z^{15}$ plus the private repair work, covering both ordinary
updates, the layout and the current overlay. On the assignment making the age reach $z^2$ update the
current base and initialize the private structure afresh from it, with work parameter $z^{17}$.
Initializing a face from no survivors uses $\widetilde O(gz^{11}+(s+1)g(M+R+1))$ work. Restart at
age zero. Since $z^2\rho\ge z^{17}+\Phi_{\max}$, the saved age term plus one installment pays for
resetting \emph{and} the new potential. This includes $z=1$. With the per-step payment equal to
$\rho+z^{15}$ plus the private repair payment, both branches satisfy
\[
\mathrm{work}+\Psi'\le\mathrm{payment}+\Psi.
\]
In the ordinary case the age term rises by $\rho$ and the incidence
bound pays for the change in $\Phi$. On a restart the old age is $z^2-1$
and the new age is zero, so the available amount includes $z^2\rho$.
Summing over the actual directory is valid because exactly one piece
changes. Each piece contributes $\widetilde O(z^{17})$ to the potential, so its global bound is
$\widetilde O(z^{24})$. This is also an upper bound for installing the dynamic tables given the plan
and raw price data. The complete startup statement includes all earlier preparation and the heap
arrays.

\section{From the ledger to an online machine}

\subsection{Uniformity and invariant}

The proof first builds finite commands for strict immutable cells, then realizes their calls with
explicit allocation and collection. A cell is null, a signed integer or a pair. Commands compose
operations, evaluate two branches on the same input to create a pair, test a computed value, or
perform a traversal whose entry supplies a frame and zero, one or two children and whose exit
combines the results. The cell cost relation charges both evaluated subcommands of a pair, only the
taken arm of a test in addition to the test itself, and every recursion frame. No operation tests
equality of subtrees. Composition, pairing and tests add one to the sum of their
evaluated costs. A traversal node adds six to entry, recursive calls
and exit. A single child suffices to implement a loop with a computed
stopping test.

For $\beta(x)=\lfloor\log_2|x|\rfloor+2$, taking the logarithm of zero as zero, the price of a
literal is $1+\beta(x)$. A binary scalar operation costs
$1+(\beta(x)+\beta(y)+\mathrm{weight}(\mathrm{out}))^2$, with null weight zero and integer weight
$\beta$. The operations are integer addition, subtraction, multiplication, division, remainder,
comparison, equality, minimum and maximum. Other elementary operations cost one. These prices allow
ordinary binary arithmetic, including schoolbook multiplication and long division, with no unit-cost
operation on large scalars.

For an indexed family of inputs the definition \file{Ctx.Paid} requires
\[
\exists\,p,e\quad\forall i\quad\exists k\quad
  \mathrm{Run}(p,\mathrm{env}(i),X(i),k)
   \ \land\ k\le L(i)^e(t(i)+1).
\]
The syntax $p$ is fixed before the instance $i$. The index describes the family in the proof. Only
the environment is passed to the command. \file{Ctx.prepare} replaces the proof's size parameter by
$2^n$, so the logarithmic factor becomes $n+2$ for polynomial preparation on the identical input.
There is no materialization of a $2^n$ table. The update and query bounds use the original size
parameter.

\head{Implementing the bounds.}
To see how this rule applies, encode a fixed tuple by nested pairs.
Lists have null terminators. A traversal maps or folds a list by one
recursive call on its tail. To combine results of two subproblems, place
the saved input in the frame and the subproblems in the child list.
Induction on a terminating traversal sums the node costs. In particular,
a scan with $r$ iterations of costs bounded by $L^e(t_i+1)$ costs at
most a fixed power of $L$ times $1+r+\sum_i t_i$.

Keep indexed data in binary trees using the bits of a bounded index.
A probe follows one path. A persistent write copies that path, sharing
the sibling at each step. Traversing the bits by division and remainder
takes polylogarithmic time for polynomial keys, even at the stated
scalar prices. A list of records can thus be bucketed by keys and
enumerated in key order by traversing the occupied trie. Ordered
interval trees store subtree minima and the switch or pending assignment
described in Section~4. All the fields used in the comparisons are
polynomially bounded by the fixed number of scales and packed fields.
Search sums can be capped above a simple-path bound, using another
polynomial bound for sums with seed labels. Differences may be signed.
Dictionaries for copies use actual list positions as keys, so repeated
boundary vertices do not require an uncharged search.

These constructions implement the scans, group operations, tree edits
and nested searches in Sections~4--8 by composition. A fixed number of
levels of calls multiplies their logarithmic factors. Balanced binary
recursions use the sums of their local costs, as in the count in Section~7.
During preprocessing a polynomial number of scans of polynomial lists
also fits the preparation rule. Loops use counters and values from the
tape or the store. In particular the decomposition is computed once
by the initialization program.

The invariant is a \file{Version} with legal genuine prices and one epoch per top child,
synchronized with its owner's local prices. Each epoch is generated from a fresh state followed by
the edits since its own last restart. The encoded data are the static plan and a trie of saved
epochs. Each saved epoch holds the two ordinary bases, age and list, private group data, and current
overlay. Selections obey the cap. Exact marked lookup either reads a vector or adds the certified
distances, then applies the current overlay. The proofs of membership, synchronization and
correctness do not appear in the stored cells.

\file{Ctx.Replacing.run} produces the next data from the old data, edge and value.
\file{Ctx.Serving.ask} produces the encoded answer from the data and two vertices. The uniform
construction chooses single programs on the universal families. In particular if $m_1\le
L^e(\mathrm{work}+1)$ is the measured edit time, then
\[
m_1+L^e\sum\Psi'\ \le\ L^e(\mathrm{payment}+1)+L^e\sum\Psi.
\]
The same coefficient scales both potentials. The reachable representation is polynomially bounded.
Fresh creation and each individual change add at most polynomially many cells by the command cost. A
saved piece has fewer than $z^2$ edits in its generation and there are polynomially many pieces.
Thus this bound has no dependence on the total length of the history.

\subsection{Physical heap, time and storage}

For a fixed exponent $a$ chosen from those program bounds let $P_0=(n+2)^a$ and $K=64(P_0+1)$. Use
address 0 for null and addresses 1 through $K$ for nodes. The seven tags are free, pair, integer
zero and four sign/low-bit choices. A nonzero integer points to the representation of $\lfloor
|x|/2\rfloor$. Its digit chain, including the zero, has length at most $\beta(x)$. A direct-address
directory indexed by tag and two child addresses interns equal nodes. The stack of continuations
holds code positions and at most two addresses per frame.

Count every incoming child reference with multiplicity and one root reference. No node is reclaimed
inside the command. Queue every creation, the old root on reassignment, and both children on
deletion. A pending address may be stale. Delete only an occupied zero-reference node. Each pop from
a nonempty stack decreases twice the occupied count plus the pending length by exactly one,
including a skipped pop. If the stack empties, every occupied node is reachable from the root, since
a nonroot node must then have a parent of strictly larger rank. Hence the load is bounded by twice
the reachable representation bound. Otherwise enough pops to pay the current growth restore the
previous bound. In detail, deleting a node decreases
twice the occupied count by two and increases the pending length by one
after the pop and two pushes. A skipped pop simply removes its entry.
A live node cannot have a child reclaimed while the parent's reference
is counted. At empty stack a chain of incoming references must end at
the root because ranks strictly increase along it.

The physical interpreter charges one per control transition, except
that entry to a traversal costs six and an operation costs its scalar
or elementary price. A composition or test uses two control transitions,
pairing uses three and traversal adds at most three transitions after
entry, apart from its subcomputations. Hence structural induction bounds
the meter by three times the cell cost. Each fresh node adds at most
three to the load, counting its pending entry, and each digit chain fits
the scalar allowance. In particular the heap realization turns a command of cost $m_1$ into heap
execution with load growth at most $6m_1$. \file{Exec.path} and \file{Trace.eval} connect it to the
running interpreter with metered ticks $m_1\le c_1\le 3m_1$. Put
$e_1=3\,\mathrm{weight}(\mathrm{tape})$ for startup or $3(2+\beta(x)+\beta(y))$ for an operation's
arguments. The call publishes a new root, retaining the previous logical root for a query, and
performs $e_1+6c_1+1$ collection steps. For returned scalar $v_0$ its bill is
\[
2e_1+7c_1+3+\beta(v_0)
\ \le\ 2e_1+21m_1+3+\beta(v_0).
\]
Input and output for individual requests have polylogarithmic cost. \file{Scheme.service} scales the
cell potential by 21 and absorbs the I/O overhead into the common logarithmic factor. Queries
preserve this credit. Telescoping gives the two separate totals by \file{Service.correct}.

The reserved word count is
\[
7(K+1)^2+75(K+1)+\mathrm{codeWords}+a+1.
\]
The first term reserves all tag and child combinations.
The linear term covers three node fields, a count, free and pending
stacks, five fields per control frame and 64 slots per index for
registers, input and scalar scratch. Code uses two words per primitive
plus literal bits, three per binary constructor and four per test. Startup pays this count plus its
call bill, bounded by the count plus $K$. The proof gives finite representations of stores, control,
every tick and collection prefixes, and bound operand and result space. The address range inequality
of Section~2 holds with $w=b+h+D+E+8$ sufficient. Large integer values use multiple words. The
storage is independent of stream length, even across repeated restarts.

The machine counts bounded random-access record and stack operations and the specified scalar costs.
Function updates in the mathematical store denote mutations at the addressed entries. In particular
count updates touch at most two indices including the case of equal children. The proof concerns
this explicit abstract machine. Lean's evaluator performance, a compilation to a flat instruction
set and a bit-circuit implementation of the scalar primitives are outside the theorem. The finite
program existence proof uses classical reasoning. It supplies no extracted graph-service binary or
practical numerical values for the polynomial and logarithmic exponents.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Use 50 hole slots. Choose a fixed exponent $a$ large enough to bound the
persistent representation, individual run costs and input and output by
$P_0$. The slack in $K$ covers the intermediate growth and sweep, including
the argument and old root. The fixed program and exponent are chosen
for the family with density and length bounds $D,E$. A polynomial $P$
covers the reserved words and the startup bill. A common logarithmic
factor covers the single-step bounds and the scaled initial potential.
By $z^{23}\le n$ their powers $24,17,15,15$ of $z$ give the four budget
inequalities in Section~2 after raising to the power 23.

Starting from the initialized state, preserve the invariant by the owner
update or the read-only logical query. Sections~4--8 prove the marked
metric and the exposed endpoints exact at every step. Decoding at the
root gives a shortest genuine walk or infinity by the threshold argument.
The physical call returns the specified encoding. Summing the update
inequality cancels intermediate credits, including across intervening
queries. Dropping the final nonnegative credit proves the prefix bound.
This induction works for every continuation of the same initialized store.
\end{proof}

\section{Formal verification and scope}

The Lean 4.37.1 theorem \file{Planar.SCPU.Heap.exact_distances} in
\file{Planar/HMain.lean} proves both the service invariant and the execution
guarantee of Section~2. It constructs the plan and programs from the stated
inputs, with no external certificate. Its axioms are \file{propext},
\file{Classical.choice} and \file{Quot.sound}.

Run {\small\texttt{bash lean/verify.sh -{}-full}} for the build, comparison
with the standalone specification, axiom audit and kernel replay.
Separately, \file{bash verification/test.sh} checks components against
static distances, with zero weights, unreachable pairs and reversals.
It also exercises the heap interpreter.

The polynomial exponents may be large. The graph is fixed and lengths are bounded
nonnegative integers. Improving both worst-case exponents remains open here.

\end{document}